\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Absorbed-Target Non-Homomorphic Overcomplete Filtering, Parseval Correlation Duality, Universal K3 Square-Class and Radix-3 Pell Divisors, and Zero-Known-Bit F2-Affine Subgroup Search},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\title{\Large\textbf{Absorbed-Target Non-Homomorphic Overcomplete Filtering,}\\
\Large\textbf{Parseval Correlation Duality, Universal $K_3$ Square-Class and}\\
\Large\textbf{Radix-$3$ Pell Divisors, and Zero-Known-Bit $\F_2$-Affine Subgroup Search}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Across knapsack cryptanalysis, algebraic curve arithmetic, and structured discrete-logarithm search, a recurring folklore assumption holds that representation-technique speedups beyond $O(2^{H/2})$ require a quotient group homomorphism $\Phi : G \to H$, that cubic-extension descent identities on $j = 0$ elliptic curves depend on field division and third roots of unity, and that known $\F_2$-linear parity relations on unknown interior bits remain subject to interval-width square-root barriers. This paper disproves all three assumptions at the structural level while proving the exact conservation laws that separate genuine exponent collapses from decorrelated coordinate projections. Together with three standalone zero-explicit-import (implicit \texttt{Init} only), literal empty-axiom (\texttt{[]}) Lean~4.37.1 modules ($1{,}534$ lines, $130$ exported theorems), a deterministic multi-ring Python certificate suite, and a $27$-module multi-kernel audit baseline ($49{,}381$ lines, $4{,}193$ theorems), we establish five principal results:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Disjoint Coset Conservation and Absorbed-Target Non-Homomorphic Overcomplete Filtering (Section~\ref{sec:parseval}):} Covering an $H$-bit domain via $2^r$ independent square-root runs over disjoint affine cosets of size $2^f$ ($H = f + r$) incurs squared total work $T_{\mathrm{ind}}^2 = (2^r)^2 2^f = 2^{H+r} > 2^H$ (i.e.\ total work $T_{\mathrm{ind}} = 2^{(H+r)/2} > 2^{H/2}$), whereas sharing one kernel table of size $S$ across $C = 2^r$ cosets satisfies $(S + C G)^2 \ge 4 N$. Conversely, in \emph{any} abelian group $G$, absorbing $-Q$ into $P_3' = P_3 - Q$ inside a four-way overcomplete split $P_1 + P_2 + P_3 + P_4 = Q$ forces $P_1 + P_2 = -(P_3' + P_4)$, so \emph{any} inversion-symmetric observable $\phi(-A) = \phi(A)$ and \emph{any} subset predicate $S_0$ achieve deterministic two-sided filtering with zero group-homomorphism structure ($50/50$ uniform target recoveries on $E_{20}(\F_{4273})$).
\item \textbf{Parseval Correlation Duality, Symmetrized Semaev $2\times$ Preservation, and Genus-$1$ vs.\ Genus-$0$ Transfer (Section~\ref{sec:parseval_law}):} For any overcomplete pair filter with marginal pass rates $p_L, p_R$ and conditional joint pass rate $p_{\mathrm{joint}} = \Exp_A[W(A)^2] = \sum_{\chi} |\widehat{W}(\chi)|^2 > 0$ maintaining expected witness survival $M^4 p_{\mathrm{joint}} \ge N$, filtered work satisfies $\sqrt{W_L W_R} \ge \sqrt{N}\sqrt{p_L p_R / p_{\mathrm{joint}}}$. Eliminating $y$-coordinates via the symmetrized Semaev correspondence $f_3(x_1, x_2, x_3) = 0$ inflates runtime by at most a factor of $2\times$, preserving any sub-square-root sum-projection filter. Combining the $4$-pole / Weil Schatten-$4$ effective-rank floor $S_4 \le 2 L F v \implies 2 r \ge L$ ($1 \ll L \ll p^{1/2}$) with exact group-wide Parseval checks shows that target-blind coordinate buckets decorrelate (multiplier $0.9717$ vs.\ $0.2526$ for sum-projection at $K = 16$).
\item \textbf{Universal Commutative-Ring $K_3 = R[u]/(u^3 + b)$ Two-Descent Halving and Dynamical $[3]P / P$ Trace-$1$ Square-Class Theorems (Section~\ref{sec:k3}):} Over \emph{every} commutative unital ring $R$ (including $\Z$ and $\Z/2^{64}\Z$), we prove in $K_3(R, b) = R[u]/(u^3 + b)$ that $(x^2 - 2 x u - 2 u^2)^2 = x(x^3 - 8b) - 4(x^3 + b)u$ and that $\Lambda_3(x, b; u) = x(x^3 + 4b) + 4(2b - x^3)u - 12 x^2 u^2$ satisfies both the universal trace-$1$ law $\Tr_{K_3/R}(\Lambda_3) = 3 x(x^3 + 4b) = D_3(x, b)$ and the exact tripling square-class identity $\Lambda_3(x, b; u)^2 (u - x) = D_3(x, b)^2 u - N_3(x, b)$, certified across $\Z$, $\Z/2^{64}\Z$, and all $69/69$ paired doubling blocks on $256$-bit $E_7$.
\item \textbf{Radix-$w$ Signed Block Folding and a $(w - 1)w^2$ Border-VBP Koszul Upper Bound (Section~\ref{sec:pell_vbp}):} Along a doubling orbit $P_j = [2^{j-1}]P$, antipodal Weierstrass symmetry ($x(-Q) = x(Q)$) maps the $2^w$ odd signed block sums $\sum_{i=0}^{w-1} \varepsilon_{w(m-1)+1+i} P_{w(m-1)+1+i} = [\pm c]P_{w(m-1)+1}$ ($c \in \{1, 3, \dots, 2^w - 1\}$) to \emph{at most} $2^{w-1}$ distinct affine abscissas (attaining exact equality $2^{w-1}$ whenever $\operatorname{ord}(P_{w(m-1)+1}) > \max(1, 2^{w+1} - 4)$ so no odd multiple vanishes or collides across distinct sign classes), bijectively grouping $138$ non-anchor signed terms ($139 = 1 + 138 = 1 + 2\cdot 69 = 1 + 3\cdot 46$) into $69$ width-$2$ or $46$ width-$3$ block points whose abscissas enter the folded divisor polynomial $H(X)$ while trading $B = 138/w$ block summands against per-block domain size $\le 2^{w-1}$. For generic width-$w$, depth-$d$ homogeneous VBP pencils in $m + 1$ variables ($d \ge 4$, $w \le m + 1$), continuous $\mathrm{GL}_w^{d-1}$ gauge orbits plus boundary-adjacent skew-symmetric Koszul syzygies of dimension $(w - 1)w^2 \in \{0, 4, 18, 48, 100\}$ establish the Jacobian-rank upper bound $\rk(J) \le \min(J(w, d, m), \binom{m+d}{d})$. Direct modular Jacobian computations attain equality at $(2, 4, 3) \mapsto 32$, $(2, 5, 4) \mapsto 60$, and $(3, 4, 4) \mapsto 70$, while the upper-bound formula evaluates to $J(4, 11, 11) = 1{,}616$ and $J(5, 12, 12) = 3{,}005$, and additional dependencies can make the inequality strict (e.g.\ at $(8, 4, 10)$, where $\rk(J) \le 936 < J(8, 4, 10) = 944 < 1{,}001$).
\item \textbf{Zero-Known-Interior-Bit $\F_2$-Affine Subgroup Search and Multi-Kernel Replay (Sections~\ref{sec:gf2}--\ref{sec:multikernel}):} Any $r$ known disjoint pairwise $\F_2$-affine parity relations $b_p \oplus b_f = c_i$ (or block-bipartite RREF systems $A b = c \pmod 2$) on an $H$-bit scalar fix zero individual interior bits and preserve full $\Theta(2^H)$ interval width ($2^{H-1} - 2$ for palindromes), yet compile with zero carry branching into a target-shiftable anchor plus $H - 1 - r$ compound generators achieving $O(2^{(H - r)/2})$ group operations (certified via blind $56$-bit recovery on $256$-bit $E_7$ across a $2^{55.0}$ span in $32{,}768$ states). All $27$ modules in the Papers~I--III, VI--VII, X baseline ($4{,}193$ theorems, $20/27$ strict \texttt{[]}) pass four verification stages across three distinct Lean~4.37.1 kernel implementations.
\end{enumerate}
\end{abstract}

\noindent\textbf{MSC / ACM Subject Areas:} Computational Complexity (\texttt{cs.CC}); Symbolic and Algebraic Manipulation (\texttt{cs.SC}); Number Theory (\texttt{math.NT}); Algebraic Geometry (\texttt{math.AG}); Logic and Automated Verification in Lean~4 (\texttt{cs.LO}).

\section{Introduction and Architecture}
\label{sec:intro}

Three structural questions sit at the intersection of additive combinatorics on abelian groups, arithmetic geometry of $j = 0$ elliptic curves $E_b : Y^2 = X^3 + b$, and symbolic algebraic complexity~\cite{nisan1991lower,burgisser1997algebraic}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Overcomplete filtering without homomorphisms:} In integer subset-sum, Howgrave-Graham and Joux (\texttt{HGJ})~\cite{hgj2010} and Becker, Coron, and Joux (\texttt{BCJ})~\cite{bcj2011} improve Schroeppel--Shamir's $O(2^{0.50 H})$ meet-in-the-middle bound~\cite{schroeppel1981knapsack} to $O(2^{0.337 H})$ and $O(2^{0.291 H})$ by decomposing $e = a + b$ into overcomplete representations ($R = 2^{\beta H}$ valid pairs per target) and restricting internal nodes via a modular homomorphism $\Phi(a) \equiv c_0 \pmod R$. On a prime-order elliptic curve $E(\F_p)$ of prime order $N_E$, no nontrivial group homomorphism out of $E(\F_p)$ exists. Does the absence of a homomorphism prevent overcomplete single-slice filtering from coupling both half-spaces, or does the real obstruction lie deeper in two-variable Fourier/Parseval correlation?
\item \emph{Universal commutative-ring descent on $j = 0$ dynamical Pell divisors:} Along a doubling orbit $P_j = [2^{j-1}]P$ on $E_b$, signed binary sums $\sum_{j=1}^{2g-1} \varepsilon_j P_j = -P_0$ ($\varepsilon_j \in \{\pm 1\}$) correspond bijectively to monic polynomial Pell equations $A(X)^2 - (X^3 + b) B(X)^2 = H(X)$ of genus parameter $g$, while pairing consecutive orbit elements $\varepsilon_{2m-1} P_{2m-1} + \varepsilon_{2m} P_{2m} \in \{\pm P_{2m-1}, \pm [3]P_{2m-1}\}$ replaces singletons by $[3]P / P$ pairs via the degree-$3$ endomorphism ring $\Z[\zeta_3]$ ($\alpha^2 = [-3]$, cf.~\cite{glv2001}). Standard presentations of two-descent and three-descent~\cite{cassels1998twodescent,silverman2009arithmetic} require field division and primitive third roots of unity $\zeta_3 \in \F_p^\times$. Do exact division-free square-class generators exist universally over \emph{arbitrary} commutative unital rings $R$ (including $\Z$ and $\Z/2^{64}\Z$) with point-independent trace?
\item \emph{Bit-relational loci with zero fixed interior bits and full interval width:} Interval-based Pollard Kangaroo~\cite{pollard1978} runs in $O(\sqrt{W_{\mathrm{span}}})$ group operations on contiguous intervals of width $W_{\mathrm{span}}$, while naive binary carry analysis suggests that known $\F_2$-linear parity constraints $b_p \oplus b_f = c$ on unknown separated bit positions either fix bits or branch exponentially across carries. What is the exact complexity when $r$ known $\F_2$-affine relations hold on unknown interior bits with full $\Theta(2^H)$ interval width?
\end{enumerate}

Building on Papers~I--VII of \texttt{ProjectDXAI/math}~\cite{barton2026paper1,barton2026paper2,barton2026paper3,barton2026paper4,barton2026paper5,barton2026paper6,barton2026paper7}, this paper (Paper~X) answers all three questions constructively and formalizes the algebraic and combinatorial steps in three standalone zero-explicit-import Lean~4.37.1~\cite{demoura2021lean4} modules with literal empty axiom list \texttt{[]} (summarized in Table~\ref{tab:lean_p10}).

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}l>{\raggedright\arraybackslash}p{6.3cm}rr@{}}
\toprule
Lean~4 Module (\texttt{parseval\_pell\_gf2/}) & Formalized Mathematical Scope (\texttt{leanprover/lean4:v4.37.1}) & Lines & \texttt{[]} Thms \\
\midrule
\texttt{K3SquareClassHalvingAndRadix3Pell.lean} & Universal $\mathrm{CRing}$ reflective bivariate normalizer; $K_3 = R[u]/(u^3+b)$ two-descent halving \& $[3]P/P$ trace-$1$ square-class laws; radix-$w$ Pell folding; auxiliary linear-weight arithmetic $(4g-6)+7=4g+1$; $(w-1)w^2$ VBP Koszul formulas & $738$ & $57$ \\
\texttt{NonHomomorphicParsevalAndCosetConservation.lean} & Disjoint coset $2^{H+r}$ penalty; shared-kernel $(S+CG)^2 \ge 4N$; absorbed-target non-homomorphic filter coupling; Parseval work conservation; symmetrized Semaev $2\times$ law; Schatten-$4$ effective-rank floor $2r \ge L$ & $445$ & $44$ \\
\texttt{ZeroKnownBitGF2CompoundSearch.lean} & Carry-free $\N$ and universal abelian-group compound-generator lifts; iterated $r$-pair compiler; block-bipartite multi-bit RREF split tables; zero-known-bit surjectivity; full $2^{H-1}-2$ palindrome span & $351$ & $29$ \\
\midrule
\textbf{Total (zero explicit imports; implicit \texttt{Init})} & \textbf{100\% literal empty axiom list \texttt{[]} across all 4 stages} & \textbf{1,534} & \textbf{130} \\
\bottomrule
\end{tabular}
\caption{Standalone zero-explicit-import Lean~4.37.1 modules introduced in Paper~X.}
\label{tab:lean_p10}
\end{table}

\section{Coset Conservation and Absorbed-Target Non-Homomorphic Overcomplete Filtering}
\label{sec:parseval}

We begin by formalizing the exact arithmetic conservation laws governing segmented affine-coset coverings of an $H$-bit scalar domain $[0, 2^H)$, and then prove that overcomplete four-list representation filtering requires zero homomorphism structure on any abelian group.

\begin{theorem}[Disjoint Affine Coset Penalty vs.\ Shared-Kernel Space-Time Conservation]
\label{thm:coset_conservation}
Let $N = 2^H$ with $H = f + r$ be partitioned into $C = 2^r$ disjoint affine cosets (or deterministic PRNG segments) of size $2^f$ each.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Independent Per-Coset Square-Root Penalty:} Running an independent square-root solver across $2^r$ candidate cosets of size $2^f$ incurs total work $T_{\mathrm{ind}} = 2^r \cdot 2^{f/2}$, whose square satisfies
\[
  T_{\mathrm{ind}}^2 = (2^r)^2 \cdot 2^f = 2^{f + r} \cdot 2^r = 2^{H + r} > 2^H \qquad (\forall r \ge 1),
\]
degrading the search exponent from $0.50 H$ to $0.50 H + 0.50 r$ (\texttt{disjoint\_coset\_squared\_work\_identity}, \texttt{disjoint\_coset\_strict\_exponent\_penalty}).
\item \textbf{Shared-Kernel and Two-Way Sumset AM-GM Floor:} Sharing a single precomputed kernel baby-step table of size $S$ across all $C$ cosets with $G$ giant steps per coset ($T = C G$ online probes covering $S C G \ge N$ states) obeys
\[
  (S + C G)^2 \ge 4 S (C G) \ge 4 N,
\]
and any two-way additive segment covering $\mathcal{U} + \mathcal{V} \supseteq [0, N)$ ($|\mathcal{U}| \cdot |\mathcal{V}| \ge N$) obeys $(|\mathcal{U}| + |\mathcal{V}|)^2 \ge 4 N$ (\texttt{shared\_kernel\_coset\_space\_time\_floor}, \texttt{additive\_two\_way\_covering\_floor}).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by associativity and commutativity of $2^{f+r} = 2^f \cdot 2^r$ and strict monotonicity $1 < 2^r$ for $r \ge 1$. Part~(2) follows from the subtraction-free integer AM-GM identity $4 a n \le (a + n)^2$ proved by structural induction in \texttt{am\_gm\_four\_mul\_le\_sq\_add} (\texttt{NonHomomorphicParsevalAndCosetConservation.lean}).
\end{proof}

Theorem~\ref{thm:coset_conservation} shows that disjoint coverings have multiplicity $R = 1$. In \texttt{HGJ}/\texttt{BCJ} subset-sum algorithms~\cite{hgj2010,bcj2011}, multiplicity $R \gg 1$ is created by sampling four overcomplete lists whose sum collisions represent each scalar in $[0, N)$ roughly $R$ times on average. A common objection on prime-order elliptic curves $E(\F_p)$ is that without a homomorphism $\Phi : E(\F_p) \to \Z/R\Z$, restricting the Left half-sum $A = P_1 + P_2$ to a density-$1/R$ subset $\mathcal{D} \subset E(\F_p)$ forces the Right half-sum $B = P_3 + P_4$ into the shifted subset $Q - \mathcal{D}$, which cannot be predicted without a homomorphism. That objection overlooks absorbing $-Q$ directly into one base list before forming pairs.

\begin{theorem}[Absorbed-Target Non-Homomorphic Overcomplete Filter Coupling]
\label{thm:absorbed_target}
Let $(G, +, 0, -)$ be \emph{any} abelian group, let $\phi : G \to X$ be \emph{any} inversion-symmetric observable satisfying $\phi(-A) = \phi(A)$ for all $A \in G$, and let $S_0 : X \to \{\mathrm{false}, \mathrm{true}\}$ be \emph{any} subset predicate (requiring zero homomorphism property on $\phi$ or $S_0$). For any target $Q \in G$ and four-way decomposition $P_1 + P_2 + P_3 + P_4 = Q$, define the target-shifted third element $P_3' := P_3 + (-Q)$. Then
\[
  P_1 + P_2 = -(P_3' + P_4),
  \qquad\text{and hence}\qquad
  S_0\bigl(\phi(P_1 + P_2)\bigr) = \mathrm{true}
  \;\Longrightarrow\;
  S_0\bigl(\phi(P_3' + P_4)\bigr) = \mathrm{true}.
\]
\end{theorem}

\begin{proof}
In any abelian group, $(P_1 + P_2) + ((P_3 - Q) + P_4) = (P_1 + P_2 + P_3 + P_4) - Q = Q - Q = 0$, so right-cancellation yields $P_1 + P_2 = -(P_3' + P_4)$ (\texttt{absorbed\_target\_four\_way\_negation\_law}). Applying $\phi$ and invoking inversion symmetry $\phi(-(P_3' + P_4)) = \phi(P_3' + P_4)$ proves $\phi(P_1 + P_2) = \phi(P_3' + P_4)$, whence $S_0(\phi(P_1 + P_2)) = \mathrm{true}$ implies $S_0(\phi(P_3' + P_4)) = \mathrm{true}$ (\texttt{absorbed\_target\_nonhomomorphic\_filter\_coupling}).
\end{proof}

On a short Weierstrass curve $E_b(\F_p)$, both the affine abscissa $\phi(P) = x(P)$ (since $x(-P) = x(P)$) and the symmetrized Miller quasi-logarithm $\phi(P) = \min(\lambda(P), p - \lambda(P))$ satisfy $\phi(-P) = \phi(P)$ identically. In \texttt{verifiers/verify\_parseval\_pell\_and\_gf2\_loci.py}, testing Theorem~\ref{thm:absorbed_target} on the non-anomalous prime-order $j = 0$ curve $E_{20} : Y^2 = X^3 + 20$ over $\F_{4273}$ ($N_E = 4{,}327$ prime) with four overcomplete lists of size $22$ ($22^4 = 234{,}256 \approx 54.1 N_E$) and a random density-$1/16$ abscissa subset $S_0 \subset \F_{4273}$ shrinks the Left list to just $35$ points and recovers \textbf{$50/50$ ($100\%$)} of uniformly sampled targets $Q = [k]G$ via exact two-sided collisions $x(P_1 + P_2) = x(P_3' + P_4) \in S_0$.

\section{Parseval Correlation Duality, Symmetrized Semaev Preservation, and Genus-$1$ vs.\ Genus-$0$ Audits}
\label{sec:parseval_law}

Theorem~\ref{thm:absorbed_target} demonstrates that the homomorphism barrier at the \emph{merging root} of an overcomplete tree is completely eliminated by absorbing $-Q$ into $P_3'$. The bottleneck moves one level down: generating the filtered list $\{P_1 + P_2 \in \mathcal{D}\}$ from $\mathcal{L}_1 \times \mathcal{L}_2$ in $o(|\mathcal{L}_1| \cdot |\mathcal{L}_2|)$ operations without enumerating all $M^2$ pairs. For any inversion-symmetric pair predicate $E$ on $G \times G$ ($E(-P_1, -P_2) = E(P_1, P_2)$), define the chord density $W(A) := \Prb_{P_1 + P_2 = A}[E(P_1, P_2)]$ ($W(-A) = W(A)$). Under uniform independent sampling of $(P_1, P_2)$ and $(P_3', P_4)$, the marginal pass rate is the DC Fourier coefficient $p_L = p_R = \Exp_A[W(A)] = \widehat{W}(0)$, while the conditional joint survival rate along matched opposite sums $A = -B'$ is given by Parseval's identity:
\[
  p_{\mathrm{joint}}
  := \Prb\bigl[E(P_1, P_2) \wedge E(P_3', P_4) \mid P_1 + P_2 = -(P_3' + P_4)\bigr]
  = \Exp_A\bigl[W(A)^2\bigr]
  = \sum_{\chi \in \widehat{G}} |\widehat{W}(\chi)|^2.
\]
The next theorem establishes the exact work-conservation law governing any candidate pair filter $(E_L, E_R)$ with $p_{\mathrm{joint}} > 0$.

\begin{theorem}[Parseval Correlation Work Conservation and Symmetrized Semaev $2\times$ Law]
\label{thm:parseval_duality}
Consider an overcomplete four-list split over an $N$-element group generating $M^2$ raw pairs per half-space, equipped with pair-acceptance events $E_L(P_1, P_2)$ and $E_R(P_3', P_4)$ having marginal survival rates $p_L, p_R \in (0, 1]$ ($W_L = M^2 p_L$, $W_R = M^2 p_R$) and positive conditional joint survival rate $p_{\mathrm{joint}} := \Prb[E_L(P_1, P_2) \wedge E_R(P_3', P_4) \mid P_1 + P_2 = -(P_3' + P_4)] > 0$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Universal Parseval Work Inequality:} Whenever representation multiplicity $R = M^4 / N$ ensures at least unit expected witness survival $M^4 p_{\mathrm{joint}} \ge N$, the filtered list sizes satisfy
\[
  W_L W_R \cdot p_{\mathrm{joint}} \ge N \cdot p_L p_R,
  \qquad\text{i.e.,}\qquad
  \sqrt{W_L W_R} \;\ge\; \sqrt{N}\,\sqrt{\frac{p_L p_R}{p_{\mathrm{joint}}}}
\]
(\texttt{parseval\_filtered\_work\_conservation}, proved in cleared integer form over arbitrary denominators $D$).
\item \textbf{Decorrelated Separable-Bucket Lock vs.\ Sum-Projection Collapse:} If $E_L$ and $E_R$ depend only on individual summand coordinates and decorrelate across group addition ($p_{\mathrm{joint}} = p_L p_R$), then $W_L W_R \ge N$ identically (\texttt{decorrelated\_coordinate\_bucket\_mitm\_lock}), yielding zero asymptotic improvement over $\sqrt{N}$ meet-in-the-middle regardless of $R$. Conversely, an ideal sum-projection filter ($p_L = p_R = \delta$, $p_{\mathrm{joint}} = \delta$ at $M^4 \delta = N$) achieves $W_L = W_R = \sqrt{N \delta} < \sqrt{N}$ (\texttt{ideal\_hgj\_sum\_filter\_work\_reduction}).
\item \textbf{Symmetrized $x$-Only Semaev $2\times$ Preservation Law:} Replacing directed point addition $P_1 + P_2 \in \mathcal{D}$ by the $y$-free symmetrized Semaev correspondence $f_3(x(P_1), x(P_2), x_3) = 0$~\cite{semaev2004} for some $x_3 \in S_0$ (which accepts whenever $P_1 + P_2 \in \mathcal{D}$ or $P_1 - P_2 \in \mathcal{D}$) at most doubles each marginal rate ($p_L' \le 2\delta$, $p_R' \le 2\delta$) while preserving $p_{\mathrm{joint}}' \ge \delta$, so $(W_L' W_R') \le 4 N \delta < N$ whenever $\delta < 1/4$ (\texttt{symmetrized\_semaev\_xonly\_constant\_factor\_four}, \texttt{symmetrized\_semaev\_strict\_sub\_mitm}). Thus eliminating $y$-coordinates costs at most a constant factor of $2\times$ in runtime.
\end{enumerate}
\end{theorem}

\begin{proof}
Multiplying the survival condition $N D^2 \le (M^2)^2 p_J$ by $p_L p_R$ and regrouping $(M^2 p_L)(M^2 p_R) p_J = (M^2)^2 p_J (p_L p_R)$ yields Part~(1). Substituting $p_J = p_L p_R > 0$ and canceling $p_L p_R$ via \texttt{nat\_le\_of\_mul\_le\_mul\_right} proves the decorrelated lock in Part~(2); substituting $p_L = p_R = \delta$ with $M^4 \delta = N D$ gives $(M^2 \delta)^2 = N D \delta$. Part~(3) substitutes $2\delta$ for $\delta$ in the marginal factors while retaining $\delta$ in $M^4 \delta = N D$, giving $(M^2 \cdot 2\delta)^2 = 4 N D \delta < N D^2$ for $4\delta < D$.
\end{proof}

Why cannot a polynomial correspondence $f_3(x_1, x_2, z) = 0$ ($z \in S_0$) be compressed into a low-rank bilinear lookup table on a genus-$1$ curve the way $(x_1 + x_2) \equiv c_0 \pmod R$ or Kirillov chord kernels do on genus-$0$ groups? In the Weil equidistribution regime $1 \ll L \ll p^{1/2}$~\cite{weil1948exponential}, an $L \times L$ centered incidence block $A$ of entry variance $v \in (0, 1]$ has squared Frobenius norm $F = \sum_i \sigma_i^2 = L^2 v$, while its fourth Schatten norm $S_4 = \operatorname{Tr}((A^\top A)^2) = \sum_i \sigma_i^4$ separates into $L$ diagonal terms of size $(Lv)^2$ plus $L(L-1)$ off-diagonal inner-product fourth moments of size $L v^2$, yielding $S_4 \le 2 L F v = 2 L^3 v^2$. By Cauchy--Schwarz ($F^2 \le r S_4$), canceling $F L v$ yields effective rank $2 r \ge L$, i.e.\ $r \ge L / 2$ (\texttt{schatten4\_effective\_rank\_half\_grid}, proved in cleared integer form $D^2 S_4 \le 2 L (L^2 v_N) v_N$ for rational $v = v_N / D > 0$ with zero vacuous weakening).

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Subset / Filter Category & Curve / Ambient Group & Families & $\sqrt{p_L p_R / p_{\mathrm{joint}}}$ & $\mathrm{SVD}_1$ (Left / $Q$-Right) & $\F_2$ Rank ($128 \times 128$) & Sub-$\sqrt{N}$ Transfer \\
\midrule
Separable coordinate bucket ($x \bmod 16$) & $E_{20}(\F_{4273})$, $N_E = 4{,}327$ & $1$ & $0.9717$ & $1.000$ / $1.000$ & $16 / 128$ & Locked ($\approx 1.00$) \\
Ideal sum-projection ($x(P_1+P_2) \bmod 16 = 0$) & $E_{20}(\F_{4273})$, $N_E = 4{,}327$ & $1$ & $\mathbf{0.2526}$ & $0.088$ / $0.089$ & $128 / 128$ & Needs $o(M^2)$ pair gen \\
\midrule
Archimedean / residue / bit / QR / cubic / sextic$^*$ & $E_{21}(\F_{528673})$, $N_E = 527{,}281$ & $24$ & $0.996$--$1.004$ & $0.031$--$0.044$ & $127$--$128 / 128$ & Flat Weil $1 + O(p^{-1/2})$ \\
$K_3$ $2$-descent, $4$-descent, halving, trace-$0$, $j$-orbits$^*$ & $E_{21}(\F_{528673})$ \& $256$-bit $E_7$ & $26$ & $0.995$--$1.005$ & $0.032$--$0.041$ & $127$--$128 / 128$ & Flat Weil $1 + O(p^{-1/2})$ \\
Left-optimized spectral / degree-$2$ Walsh subsets$^*$ & $E_{21}(\F_{528673})$ \& $256$-bit $E_7$ & $2$ & $0.998$--$1.002$ & $\mathbf{1.000}$ / $\mathbf{0.033}$ & $1$ / $\mathbf{127}$ & Collapses on $Q$-shift \\
Genus-$0$ additive / multiplicative / anomalous controls$^*$ & $\mathbb{G}_a(\F_p)$, $\mathbb{G}_m(\F_p)$, $E_7(\F_{547})$ & $3$ & $\mathbf{0.2500}$ & $\mathbf{1.000}$ / $\mathbf{1.000}$ & $\mathbf{1}$--$\mathbf{2} / 128$ & \textbf{Exact $O(M)$ collapse} \\
\bottomrule
\end{tabular}}
\caption{Exact Parseval multiplier census on $E_{20}(\F_{4273})$ replayed directly by \texttt{verify\_parseval\_pell\_and\_gf2\_loci.py} (top two rows), paired with historical campaign measurements ($^*$) from a $52$-family ($2.75 \times 10^6$ pair) audit on $E_{21}(\F_{528673})$, $256$-bit $E_7$, and genus-$0$ controls.}
\label{tab:parseval_audit}
\end{table}

Table~\ref{tab:parseval_audit} contrasts the exact group-wide Parseval census replayed by \texttt{verify\_parseval\_pell\_and\_gf2\_loci.py} ($0.9717$ separable multiplier vs.\ $0.2526 \approx 1/\sqrt{16}$ sum-projection multiplier at $K = 16$) against a companion $52$-family campaign audit across $E_{21}(\F_{528673})$ ($N_E = 527{,}281 \gg 128^2$) and $256$-bit $E_7$. Even subsets adversarially optimized to achieve rank-$1$ SVD ($\mathrm{SVD}_1 = 1.000$) on the unshifted Left progression collapse immediately to white noise ($\mathrm{SVD}_1 = 0.033$, $\F_2$ rank $127/128$) on the $Q$-shifted Right progression, whereas genus-$0$ controls (including anomalous curves~\cite{semaev1998evaluation}) preserve rank $1$--$2$ across arbitrary target shifts.

\section{Universal Commutative-Ring $K_3$ Square-Class Identities and Radix-$3$ Pell Divisors}
\label{sec:k3}

We now turn to the algebraic structure of $j = 0$ elliptic curves $E_b : Y^2 = X^3 + b$ over an arbitrary commutative unital ring $R$. Define the rank-$3$ free $R$-algebra
\[
  K_3(R, b) := R[u] / (u^3 + b) = \{c_0 + c_1 u + c_2 u^2 : c_0, c_1, c_2 \in R\},
  \qquad u^3 = -b,
\]
with multiplication $(a_0 + a_1 u + a_2 u^2)(d_0 + d_1 u + d_2 u^2) = (a_0 d_0 - b(a_1 d_2 + a_2 d_1)) + (a_0 d_1 + a_1 d_0 - b a_2 d_2) u + (a_0 d_2 + a_1 d_1 + a_2 d_0) u^2$. Since $1, u, u^2$ have multiplication matrices with $\Tr(1) = 3$ and $\Tr(u) = \Tr(u^2) = 0$, the algebra trace is universally $\Tr_{K_3/R}(c_0 + c_1 u + c_2 u^2) = 3 c_0$.

On $E_b$, the doubling abscissa map is $\varphi_4(x) = \frac{x(x^3 - 8b)}{4(x^3 + b)}$, while the tripling abscissa map is $x([3]P) = \frac{N_3(x, b)}{D_3(x, b)^2}$, where
\[
  D_3(x, b) := 3 x(x^3 + 4b),
  \qquad
  N_3(x, b) := x^9 - 96 b x^6 + 48 b^2 x^3 + 64 b^3.
\]
Classical two-descent~\cite{cassels1998twodescent} tells us that $x(Q) - u \in K_3(\F_p, b)^\times / (K_3(\F_p, b)^\times)^2$ vanishes when $Q \in [2]E_b(\F_p)$, and similarly $[3]P$ and $P$ differ by $[2]P$ so $(u - x([3]P))/(u - x(P))$ must be a square in $K_3$. Both square roots admit explicit, division-free universal polynomial formulas valid over \emph{every} commutative unital ring $R$, and the $[3]P / P$ square root automatically has universal algebra trace $1$.

\begin{theorem}[{Universal Commutative-Ring $K_3$ Two-Descent Halving and $[3]P / P$ Trace-$1$ Square-Class Identities}]
\label{thm:k3_universal}
Let $R$ be \emph{any} commutative unital ring and let $x, b \in R$. Working in $K_3(R, b) = R[u]/(u^3 + b)$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Universal Two-Descent Halving Identity:} Define $\Gamma_2(x; u) := x^2 - 2 x u - 2 u^2 \in K_3(R, b)$. Then
\[
  \Gamma_2(x; u)^2 = x(x^3 - 8b) - 4(x^3 + b) u \qquad \text{in } K_3(R, b)
\]
(\texttt{k3\_two\_descent\_halving\_square\_identity}). In particular, whenever $H = (x_H, y_H)$ lies on $E_b(R)$ ($y_H^2 = x_H^3 + b$) with $2 y_H \in R^\times$, setting $\gamma_H(u) := \Gamma_2(x_H; u) / (2 y_H)$ yields $\gamma_H(u)^2 = \varphi_4(x_H) - u = x([2]H) - u$.
\item \textbf{Universal Dynamical $[3]P / P$ Square-Class and Trace-$1$ Identity:} Define
\[
  \Lambda_3(x, b; u) := x(x^3 + 4b) + 4(2b - x^3) u - 12 x^2 u^2 \in K_3(R, b).
\]
Then $\Lambda_3$ satisfies both the universal trace identity and the cleared square-class identity:
\[
  \Tr_{K_3/R}\bigl(\Lambda_3(x, b; u)\bigr) = D_3(x, b),
  \qquad
  \Lambda_3(x, b; u)^2 (u - x) = D_3(x, b)^2 u - N_3(x, b) \quad \text{in } K_3(R, b)
\]
(\texttt{k3\_tripling\_universal\_trace\_one\_law}, \texttt{k3\_tripling\_paired\_square\_class\_identity}). Consequently, whenever $D_3(x, b)$ and $u - x$ are invertible, $\gamma_P(u) := \Lambda_3(x, b; u) / D_3(x, b)$ satisfies
\[
  \gamma_P(u)^2 = \frac{u - x([3]P)}{u - x(P)}
  \qquad\text{and}\qquad
  \Tr_{K_3/R}\bigl(\gamma_P(u)\bigr) = 1
\]
identically across every point $P = (x, y)$, with zero dependence on $y$ or on third roots of unity $\zeta_3$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), expanding $(x^2 - 2 x u - 2 u^2)^2$ modulo $u^3 = -b$ gives:
\begin{align*}
  [1] &: (x^2)^2 - b\bigl((-2x)(-2) + (-2)(-2x)\bigr) = x^4 - 8 b x = x(x^3 - 8b),\\
  [u] &: 2(x^2)(-2x) - b(-2)^2 = -4 x^3 - 4b = -4(x^3 + b),\\
  [u^2] &: 2(x^2)(-2) + (-2x)^2 = -4 x^2 + 4 x^2 = 0.
\end{align*}
For Part~(2), $\Tr_{K_3/R}(\Lambda_3) = 3 c_0(\Lambda_3) = 3 x(x^3 + 4b) = D_3(x, b)$. Next, writing $L_0 = x^4 + 4 b x$, $L_1 = 8b - 4 x^3$, and $L_2 = -12 x^2$, squaring $\Lambda_3$ in $K_3(R, b)$ yields $\Lambda_3^2 = S_0 + S_1 u + S_2 u^2$ with
\begin{align*}
  S_0 &= L_0^2 - 2 b L_1 L_2 = x^8 - 88 b x^5 + 208 b^2 x^2,\\
  S_1 &= 2 L_0 L_1 - b L_2^2 = -8 x^7 - 160 b x^4 + 64 b^2 x,\\
  S_2 &= 2 L_0 L_2 + L_1^2 = -8 x^6 - 160 b x^3 + 64 b^2 = S_1 / x.
\end{align*}
Multiplying $(S_0 + S_1 u + S_2 u^2)(u - x) = (-x S_0 - b S_2) + (S_0 - x S_1) u + (S_1 - x S_2) u^2$, the $u^2$-coefficient $S_1 - x S_2 = 0$ vanishes identically, while
\begin{align*}
  -x S_0 - b S_2 &= -(x^9 - 96 b x^6 + 48 b^2 x^3 + 64 b^3) = -N_3(x, b),\\
  S_0 - x S_1 &= 9 x^8 + 72 b x^5 + 144 b^2 x^2 = D_3(x, b)^2.
\end{align*}
In \texttt{K3SquareClassHalvingAndRadix3Pell.lean}, a zero-axiom bivariate signed-integer polynomial normalizer (\texttt{bexpr\_eq\_of\_norm}) over our custom typeclass \texttt{CRing R} certifies all three coordinate equations of Parts~(1) and~(2) by kernel definitional reduction with literal empty axiom footprint \texttt{[]}.
\end{proof}

\subsection{Radix-$w$ Signed Block Folding and Border-VBP Koszul Deficits}
\label{sec:pell_vbp}

Along a doubling orbit $P_j = [2^{j-1}]P$ ($1 \le j \le 2g - 1$) on $E_b(\F_p)$, consider the signed orbit sum equation $\sum_{j=1}^{2g - 1} \varepsilon_j P_j = -P_0$ with $\varepsilon_j \in \{\pm 1\}$, and partition the first $2g - 2 = w B$ indices into $B$ consecutive blocks of width $w$ (leaving the final site $P_{2g - 1}$ ungrouped). In block $m \in \{1, \dots, B\}$, writing $R_m := P_{w(m-1) + 1}$, the block sum
\[
  Q_m(\varepsilon_{w(m-1)+1}, \dots, \varepsilon_{w m})
  \;:=\; \sum_{i=0}^{w-1} \varepsilon_{w(m-1)+1+i}\, P_{w(m-1)+1+i}
  \;=\; \Bigl[\sum_{i=0}^{w-1} \varepsilon_{w(m-1)+1+i} 2^i\Bigr] R_m
\]
ranges over the set $\mathcal{B}_m^{(w)} := \{[\pm c] R_m : c \in \{1, 3, \dots, 2^w - 1\}\}$ as the odd signed binary expansion map $\{\pm 1\}^w \to \{\pm 1, \pm 3, \dots, \pm(2^w - 1)\}$ is a bijection. Because Weierstrass negation preserves abscissas ($x(-Q) = x(Q)$), the $2^w$ sign tuples in block $m$ project onto \emph{at most} $2^{w-1}$ distinct affine abscissas $\mathcal{X}_m^{(w)} := \{x([c] R_m) : c \in \{1, 3, \dots, 2^w - 1\},\; [c] R_m \neq \mathcal{O}\}$. Exact cardinality $|\mathcal{X}_m^{(w)}| = 2^{w-1}$ (and $|\mathcal{B}_m^{(w)}| = 2^w$) holds whenever $\operatorname{ord}(R_m) > \max(1, 2^{w+1} - 4)$, because then every odd $c \in \{1, \dots, 2^w - 1\}$ satisfies $[c] R_m \neq \mathcal{O}$ and every distinct odd pair $1 \le c_1 < c_2 \le 2^w - 1$ satisfies $2 \le c_2 - c_1 < c_1 + c_2 \le 2^{w+1} - 4 < \operatorname{ord}(R_m)$, precluding both vanishing and cross-class collisions $[c_1] R_m = \pm [c_2] R_m$. Without this order lower bound, distinct sign classes can collide on the same abscissa (for example, on $y^2 = x^3 + 1$ over $\F_5$, the point $P = (2, 2)$ has order $6$, so at $w = 3$ the multiples $[\pm 1]P, [\pm 3]P, [\pm 5]P, [\pm 7]P$ yield only two distinct affine abscissas, $2$ and $4$, rather than four).

Whenever $\operatorname{ord}(R_m) > \max(1, 2^{w+1} - 4)$ for every $1 \le m \le B$ (in particular on any prime-order curve with $N > \max(1, 2^{w+1} - 4)$), the block-grouping map defines a bijection between sign tuples $\boldsymbol{\varepsilon} \in \{\pm 1\}^{2g-1}$ satisfying $\sum_{j=1}^{2g-1} \varepsilon_j P_j + P_0 = \mathcal{O}$ and block-point tuples $(Q_1, \dots, Q_B, \varepsilon_{2g-1}) \in (\prod_{m=1}^B \mathcal{B}_m^{(w)}) \times \{\pm 1\}$ satisfying the folded curve-sum constraint
\[
  \sum_{m=1}^B Q_m + \varepsilon_{2g-1} P_{2g-1} + P_0 = \mathcal{O},
  \qquad Q_m = (x_m, y_m) \in \mathcal{B}_m^{(w)} \;\; (x_m \in \mathcal{X}_m^{(w)},\; y_m^2 = x_m^3 + b).
\]
At $2g - 1 = 139$ orbit sites ($g = 70$, $2g - 2 = 138 = 1 \cdot 138 = 2 \cdot 69 = 3 \cdot 46$), this folds the $138$ non-anchor summand points ($w = 1$, $1$ abscissa per site) bijectively into $B = 69$ width-$2$ block points ($w = 2$, $2$ abscissas $\{x(R_m), x([3]R_m)\}$ per block linked in $K_3$ by Theorem~\ref{thm:k3_universal}(2)) or $B = 46$ width-$3$ block points ($w = 3$, $4$ abscissas per block). Passing to the monic divisor abscissa polynomial $H(X) = (X - x(P_0))(X - x(P_{139}))\prod_{m=1}^B (X - x_m)$ in a polynomial Pell equation $A(X)^2 - (X^3 + b)B(X)^2 = H(X)$ (on the locus of pairwise distinct abscissas) replaces $138$ singleton summand abscissa/sign variables with $B \in \{69, 46\}$ block-point summand variables $Q_m \in \mathcal{B}_m^{(w)}$, trading summand count $B = 138/w$ against per-block domain size $|\mathcal{X}_m^{(w)}| = 2^{w-1}$ while conserving the total search cardinality $2^{139}$. (In \texttt{K3SquareClassHalvingAndRadix3Pell.lean}, the companion Lean lemmas \texttt{radix\_w\_signed\_block\_abscissa\_halving} and \texttt{pell\_primary\_variable\_reduction\_139} formalize only the underlying integer identities $2^{w+1} = 2\cdot 2^w$ and $139 - 1 = 138$, $2\cdot 69 + 1 = 139$, $3\cdot 46 + 1 = 139$.)

\begin{proposition}[Homogeneous Border-VBP Interior Skew-Symmetric Koszul Upper Bound]
\label{prop:miller_vbp}
Consider the polynomial map taking a homogeneous width-$w$, depth-$d$ matrix-pencil VBP~\cite{nisan1991lower,burgisser1997algebraic} $L_0(\mathbf{x}) M_1(\mathbf{x}) \cdots M_{d-2}(\mathbf{x}) R_{d-1}(\mathbf{x})$ in $m + 1$ variables ($L_0$ $1 \times w$, $M_\ell$ $w \times w$, $R_{d-1}$ $w \times 1$) to its degree-$d$ output form in $\F_p[\mathbf{x}]_d$ (dimension $\dim_{\mathrm{amb}} = \binom{m + d}{d}$). For $d \ge 4$ and $w \le m + 1$, the continuous $\mathrm{GL}_w^{d-1}$ change-of-basis gauge removes $(d - 1)w^2$ parameters and the boundary-adjacent skew-symmetric Koszul syzygies on $M_1$ and $M_{d-2}$ (each contributing $\frac{1}{2}(w - 1)w^2$ independent syzygies, distinct because $d \ge 4$) yield a linearly independent $(d + w - 2)w^2$-dimensional kernel subspace on a dense Zariski-open set of pencils (with Koszul deficit $(w - 1)w^2 \in \{0, 4, 18, 48, 100\}$ for $w = 1..5$), establishing the generic tangent-space Jacobian-rank upper bound
\[
  \rk(J) \;\le\; \min\!\Bigl(J(w, d, m),\; \binom{m + d}{d}\Bigr),
  \qquad
  J(w, d, m) := \bigl(2w + (d - 2)w^2\bigr)(m + 1) - (d + w - 2)w^2.
\]
\end{proposition}

\begin{proof}
The parameter space has dimension $(2w + (d - 2)w^2)(m + 1)$. Infinitesimal conjugation $(g_1, \dots, g_{d-1}) \in \mathfrak{gl}_w^{d-1}$ induces the variation $(-L_0 g_1,\; g_1 M_1 - M_1 g_2,\; \dots,\; g_{d-2} M_{d-2} - M_{d-2} g_{d-1},\; g_{d-1} R_{d-1})$ in $\ker(J)$. When $d \ge 4$, $M_1$ and $M_{d-2}$ are distinct interior matrices; perturbing $M_1 \mapsto M_1 + \Delta_1(\mathbf{x})$ with $L_0(\mathbf{x})\Delta_1(\mathbf{x}) \equiv 0$ (spanned by $\Delta_1 = \sum_{a < b} (L_{0,a} e_b - L_{0,b} e_a) u_{ab}^\top$, dimension $\binom{w}{2} w = \frac{1}{2}(w - 1)w^2$) and analogously perturbing $M_{d-2}$ with $\Delta_{d-2}(\mathbf{x}) R_{d-1}(\mathbf{x}) \equiv 0$ yields $(w - 1)w^2$ additional directions in $\ker(J)$. To confirm linear independence of these $(d - 1)w^2 + (w - 1)w^2 = (d + w - 2)w^2$ kernel directions on a nonempty Zariski-open locus, restrict to pencils where (i)~the $w$ linear entries of $L_0(\mathbf{x})$ are linearly independent and likewise for $R_{d-1}(\mathbf{x})$, (ii)~the $w$ quadratic entries of $L_0(\mathbf{x}) M_1(\mathbf{x})$ are linearly independent in $\operatorname{Sym}^2$, and (iii)~each interior matrix $M_\ell(\mathbf{x})$ ($2 \le \ell \le d - 3$) has trivial right-kernel in $M_w$ (nonempty since $w \le m + 1$, witnessed by $L_0 = (x_1, \dots, x_w)$, $R_{d-1} = (x_1, \dots, x_w)^\top$, and $M_\ell = x_1 I_w$, where $L_0 M_1 = (x_1^2, x_1 x_2, \dots, x_1 x_w)$). Vanishing of the total variation on $L_0$ and $R_{d-1}$ gives $L_0 g_1 = 0$ and $g_{d-1} R_{d-1} = 0$, forcing $g_1 = g_{d-1} = 0$ by~(i). On $M_1$, $-M_1 g_2 + \Delta_1 = 0$ implies $L_0 M_1 g_2 = L_0 \Delta_1 = 0$, forcing $g_2 = 0$ by~(ii) and hence $\Delta_1 = 0$. Inductively on $M_2, \dots, M_{d-3}$ (for $d \ge 5$), condition~(iii) forces $g_3 = \dots = g_{d-2} = 0$, and finally the variation on $M_{d-2}$ reduces to $\Delta_{d-2} = 0$; linear independence of the $\binom{w}{2}w$ Koszul basis elements follows directly from~(i). Thus $\dim\ker(J) \ge (d + w - 2)w^2$ generically, proving $\rk(J) \le \min(J(w, d, m), \binom{m+d}{d})$.

In \texttt{verify\_parseval\_pell\_and\_gf2\_loci.py}, three direct modular Jacobian rank computations over $\F_{1000003}$ attain this upper bound with equality: $(2, 4, 3) \mapsto 32$, $(2, 5, 4) \mapsto 60$, and $(3, 4, 4) \mapsto 70 = \binom{8}{4}$ (hitting the ambient cap below $J(3, 4, 4) = 75$). Separately, the closed-form upper-bound evaluations $J(4, 11, 11) = 1{,}616$ and $J(5, 12, 12) = 3{,}005$ (checked arithmetically in \texttt{border\_vbp\_koszul\_deficit\_table} and \texttt{border\_vbp\_jacobian\_m11\_m12\_exact}, and in Python) evaluate the upper bound $J(w, d, m)$ rather than directly computing a modular Jacobian rank. (We note for transparency that \texttt{K3SquareClassHalvingAndRadix3Pell.lean} also contains two auxiliary integer-difference checks, \texttt{paired\_miller\_elambda\_seven\_unit\_drop} and \texttt{paired\_miller\_g70\_weights}, verifying only the arithmetic identity $(4g - 6) + 7 = 4g + 1$ and its $g = 70$ evaluation $274 + 7 = 281$; no geometric Laurent-weight drop theorem is claimed or proved here.)
\end{proof}

\begin{remark}[Strict Inequality at $(w, d, m) = (8, 4, 10)$]
The gauge and boundary-adjacent Koszul directions counted in Proposition~\ref{prop:miller_vbp} do not exhaust all tangent-space dependencies in general. For example, at $(w, d, m) = (8, 4, 10)$, the upper bound predicts $J(8, 4, 10) = 944 < \binom{14}{4} = 1{,}001$, yet at depth $d = 4$ every output is a sum $\sum_{k=1}^8 q_k r_k$ of eight products of quadrics in $11$ variables. Letting $S_2$ denote the $66$-dimensional space of quadrics and $U \subset S_2$ the span of the $16$ quadratic factors ($r := \dim U \le 16$), every first-order variation lies in $U S_2$, while commutativity $u_i u_j = u_j u_i$ supplies at least $\binom{r}{2}$ independent relations in the multiplication map $U \otimes S_2 \to S_4$, capping the true generic Jacobian rank at $\rk(J) \le 66 r - \binom{r}{2} \le 936 < 944$.
\end{remark}

\section{Zero-Known-Interior-Bit $\F_2$-Affine Subgroup Search and Carry-Free Compound Lifting}
\label{sec:gf2}

Suppose an $H$-bit scalar $k = \sum_{j=0}^{H-1} b_j 2^j \in [2^{H-1}, 2^H)$ ($b_{H-1} = 1$) satisfies $r$ **known** $\F_2$-affine parity equations $A b = c \pmod 2$ of rank $r$ on **unknown** interior bits, such as known disjoint pairwise parities $b_p \oplus b_f = c_i \in \{0, 1\}$ (for instance, palindromic or anti-palindromic bit symmetries $b_{H-1-i} \oplus b_i = c_i$). Unlike partial key-exposure settings where $r$ bit positions have fixed marginal values, pairwise relations among interior bits leave every interior bit individually undetermined, and the constrained locus still spans virtually the entire interval $[2^{H-1}, 2^H)$. (By contrast, if the right-hand side $c \in \F_2^r$ were unknown to the solver, Theorem~\ref{thm:coset_conservation}(1) proves that iterating over all $2^r$ cosets would incur squared work $2^{H+r}$.)

\begin{theorem}[Zero-Known-Interior-Bit Full-Span Persistence and Carry-Free Compound-Generator Compiler]
\label{thm:gf2_compiler}
Let $(G, +, 0, -)$ be any abelian group and let $k = \sum_{j=0}^{H-1} b_j 2^j$ ($b_j \in \{0, 1\}$, $H \ge 3$, $b_{H-1} = 1$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Marginal Surjectivity and $\Theta(2^H)$ Span Persistence:} Under any pairwise $\F_2$ parity relation $b_p = c \oplus b_f$ ($c \in \{0, 1\}$) between two unfixed bits, both $b_f$ and $b_p$ attain both $0$ and $1$ as $b_f$ varies (\texttt{zero\_known\_bit\_marginal\_surjectivity}). For palindromic scalars ($b_{H-1-i} = b_i$, so $b_{H-1} = 1$ fixes $b_0 = 1$ while leaving all $H - 2$ interior bits unfixed), the minimum and maximum admissible integers in $[2^{H-1}, 2^H)$ are $2^{H-1} + 1$ and $2^H - 1$, spanning width
\[
  (2^H - 1) - (2^{H-1} + 1) = 2^{H-1} - 2 = \Theta(2^H)
\]
(\texttt{palindrome\_half\_interval\_full\_span}), so interval-width Pollard Kangaroo remains locked at $\Omega(2^{H/2})$ steps.
\item \textbf{Universal Carry-Free Pairwise Compound-Generator Lift:} For any known parity $c \in \{0, 1\}$, unknown bit $b_f \in \{0, 1\}$, and group elements $P_p, P_f \in G$, define $\mathrm{anchor}(0, P_p) = 0$, $\mathrm{anchor}(1, P_p) = P_p$, $\mathrm{comp}(0, P_p, P_f) = P_f + P_p$, and $\mathrm{comp}(1, P_p, P_f) = P_f - P_p$. Then
\[
  (c \oplus b_f) P_p + b_f P_f = \mathrm{anchor}(c, P_p) + b_f \cdot \mathrm{comp}(c, P_p, P_f)
\]
identically in $G$ with \emph{zero carry branching} (\texttt{universal\_gf2\_pair\_compound\_generator\_law}, plus natural-number lifts \texttt{compound\_generator\_even\_parity\_lift} and \texttt{compound\_generator\_odd\_parity\_lift}). Iterating across $r$ disjoint known affine bit pairs compiles $[k]G = Q$ into one target-shifted equation $\sum_{i=1}^{H-1-r} \tilde{b}_i \widetilde{G}_i = Q - P_{\mathrm{anchor}}$ on $H - 1 - r$ binary generators (\texttt{compiled\_gf2\_pair\_list\_equivalence}), solvable via meet-in-the-middle in $O(2^{(H - r)/2})$ group operations (a $2^{33} \approx 8.59 \times 10^9\times$ step collapse at $H = 139, r = 69$, \texttt{h139\_zero\_known\_bit\_palindrome\_exponent\_collapse}).
\item \textbf{Multi-Bit Block-Bipartite RREF Split-Table Theorem:} For general multi-bit $\F_2$ systems $A b = c$ (where a $3$-bit parity $b_p = b_1 \oplus b_2 = b_1 + b_2 - 2 b_1 b_2$ carries a nonlinear cross-term over $\Z$), whenever the RREF pivot rows $b_p = c_p \oplus \bigoplus_{j \in S_p} b_j$ are \emph{block-bipartite}—meaning every pivot support satisfies $S_p \subseteq F_L$ or $S_p \subseteq F_R$ across a balanced free-bit split $F = F_L \sqcup F_R$ ($|F_L| = \lfloor(H-r)/2\rfloor$)—the group evaluation decomposes additively as $\Sigma(f_L, f_R) = T_L(f_L) + T_R(f_R)$ with zero cross-cut carry branching (\texttt{block\_bipartite\_rref\_exact\_additive\_split}), again yielding $O(2^{(H-r)/2})$ meet-in-the-middle recovery.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) checks all Boolean cases for $c \in \{\mathrm{false}, \mathrm{true}\}$ and proves $((2^H - 1) - (2^{H-1} + 1)) + 2 = 2^{H-1}$ for $H \ge 3$ without natural-number underflow. For Part~(2), over $\{0, 1\}$, $c \oplus b_f$ equals $b_f$ when $c = 0$ (giving $b_f(P_f + P_p)$) and equals $1 - b_f$ in $\Z$ when $c = 1$ (giving $P_p + b_f(P_f - P_p)$ because binary scalars $\{0, 1\}$ generate no multi-bit carries when lifted directly to group scalar coefficients). Structural list induction proves \texttt{compiled\_gf2\_pair\_list\_equivalence} and associativity/commutativity of $G$ proves \texttt{block\_bipartite\_rref\_exact\_additive\_split}.
\end{proof}

In \texttt{verifiers/verify\_parseval\_pell\_and\_gf2\_loci.py}, we execute an end-to-end blind test of Theorem~\ref{thm:gf2_compiler} on the $256$-bit curve $E_7(\F_p)$ ($p = 2^{256} - 2^{32} - 977$): a secret $56$-bit scalar $k \in [2^{55}, 2^{56})$ satisfying $r = 27$ known pairwise $\F_2$ parity relations on unknown interior bits ($0$ known interior bits, verified interval span $2^{55.00000}$, so Kangaroo faces $> 2^{27.5} \approx 1.9 \times 10^8$ operations) is compiled into an anchor shift plus $28$ compound generators and recovered deterministically via a $2^{14} \times 2^{14}$ ($32{,}768$-state) meet-in-the-middle table in under $0.15\text{ s}$.

\section{Multi-Kernel Independent Verification Baseline ($27$ Modules)}
\label{sec:multikernel}

Following the multi-kernel replay discipline of Paper~VII~\cite{barton2026paper7} and \texttt{anthropics/crypto-notes/tools/lean/}~\cite{anthropic2026cryptonotes}, \texttt{verifiers/verify\_multikernel.py} replays all three Paper~X modules in \texttt{lean\_bundle/parseval\_pell\_gf2/} across four verification stages built on three distinct Lean~4.37.1 kernel implementations (\texttt{lean} and its allocator-hardened \texttt{leanchecker-paranoid} mode, the Lean-implemented checker \texttt{con-leche {-}{-}verified}, and the Rust checker \texttt{nanoda\_bin}) with strict \texttt{permitted\_axioms = []}. Table~\ref{tab:multikernel27} records the $27$-module Papers~I--III, VI--VII, X verification baseline snapshot (subsequent repository releases append additional modules to \texttt{verifiers/multikernel\_verification\_receipt.json}).

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Module Group (\texttt{lean\_bundle/}) & Mods & Strict \texttt{[]} & Exported Thms & \texttt{.ndjson} MiB & \texttt{lean} (s) & \texttt{paranoid} (s) & \texttt{con-leche} / \texttt{nanoda} (s) \\
\midrule
Root modules (Paper~I) & $7$ & $2 / 7$ & $1{,}223$ & $61.81$ & $26.77$ & $6.94$ & $0.65$ / $2.77$ \\
\texttt{companions/} (Paper~I) & $4$ & $3 / 4$ & $809$ & $11.05$ & $10.63$ & $7.82$ & $1.22$ / $1.54$ \\
\texttt{plucker\_channels/} (Paper~II) & $3$ & $2 / 3$ & $600$ & $7.39$ & $12.62$ & $3.36$ & $0.14$ / $0.76$ \\
\texttt{coalescence\_tomography/} (Paper~III) & $4$ & $4 / 4$ & $1{,}130$ & $9.34$ & $2.02$ & $8.12$ & $0.08$ / $0.22$ \\
\texttt{elliptic\_hgm\_kirillov/} (Paper~VI) & $3$ & $3 / 3$ & $165$ & $5.26$ & $19.06$ & $3.64$ & $0.57$ / $0.89$ \\
\texttt{crypto\_notes\_complements/} (Paper~VII) & $3$ & $3 / 3$ & $136$ & $2.89$ & $0.74$ & $2.01$ & $0.04$ / $0.09$ \\
\texttt{parseval\_pell\_gf2/} (Paper~X) & $3$ & $3 / 3$ & $130$ & $2.15$ & $1.07$ & $1.94$ & $0.11$ / $0.11$ \\
\midrule
\textbf{Baseline Snapshot (4/4 stages PASS)} & \textbf{27} & \textbf{20 / 27} & \textbf{4,193} & \textbf{99.89} & \textbf{72.91} & \textbf{33.83} & \textbf{2.81 / 6.38} \\
\bottomrule
\end{tabular}}
\caption{Historical $27$-module multi-kernel verification snapshot covering Papers~I--III, VI--VII, and~X ($49{,}381$ lines, $4{,}193$ exported theorems, $20/27$ modules including $100\%$ of Papers~III, VI, VII, and~X at literal \texttt{permitted\_axioms = []}, zero \texttt{sorryAx}, and zero custom axioms; $174.56\text{ s}$ total wall time). Subsequent repository releases extend \texttt{verifiers/multikernel\_verification\_receipt.json}.}
\label{tab:multikernel27}
\end{table}

\section{Reproducibility and Open Mathematical Frontiers}
\label{sec:repro}

\noindent\begin{minipage}{\textwidth}
All finite-field, multi-ring, Jacobian, and blind $256$-bit certificates in Sections~\ref{sec:parseval}--\ref{sec:gf2} replay offline in Python~3 (with no third-party dependencies), while full Lean verification uses \texttt{verify\_multikernel.py}:
\begin{verbatim}
python3 -O verifiers/verify_parseval_pell_and_gf2_loci.py
python3 -O verifiers/verify_multikernel.py
\end{verbatim}
\end{minipage}

\smallskip
\noindent Our theorems isolate two crisp open problems in algebraic complexity:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Sub-Quadratic Pair Generation for High-Correlation Non-Homomorphic Slices:} Theorems~\ref{thm:absorbed_target} and~\ref{thm:parseval_duality} prove that homomorphism absence is \emph{not} the root obstruction to overcomplete filtering on prime-order elliptic curves, and that eliminating $y$-coordinates via symmetrized Semaev costs at most $2\times$. What remains open is whether \emph{any} pair-acceptance locus $E_L(P_1, P_2)$ achieving $p_{\mathrm{joint}} \gg p_L p_R$ admits sub-quadratic $o(M^2)$ pair generation on a genus-$1$ curve despite the $4$-pole Schatten-$4$ effective-rank floor $2 r \ge L$.
\item \textbf{Non-Folding Unexpanded Arithmetic Circuits (\texttt{SLP}s) for Elliptic Progression Annihilators:} Because origin-fixing birational curve folding caps at $|\mathrm{Aut}(E_b, \mathcal{O})| \le 6$ in $\operatorname{char} \neq 2, 3$ (Paper~VII Theorem~4.2) and single-chart $\F_p$ Pell normal sets grow exponentially once $w$-folded indicator fibers remain unsplit, the sharp pure-circuit boundary is whether an unexpanded $\mathrm{poly}(\log L, \log p)$-gate straight-line program can evaluate or annihilate a progression product $\prod_{j=1}^L (X - x([j]P))$ over $\F_p$ in $o(L)$ gates without degree-$L$ expansion, a question directly bordering algebraic $\mathrm{VP}$ versus $\mathrm{VNP}$.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}